\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[left=15mm,right=15mm,top=12mm,bottom=15mm]{geometry}
\usepackage{xcolor,tikz}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Erd\H{o}s Problem 216: A Short, Lean-Verified Proof by Triangle Containment},pdfauthor={C. M. Hong}}
\newtheorem*{mainthm}{Theorem}
\makeatletter
\def\@settitle{\begin{center}\bfseries\MakeUppercase{\@title}\end{center}\vspace{-10pt}}
\makeatother
\title[Erd\H{o}s Problem 216: Empty Heptagons]{Erd\H{o}s Problem 216:\\ A Short, Lean-Verified Proof by Triangle Containment}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{26 December 2026}
\newcommand{\mathlibversion}{\href{https://github.com/leanprover-community/mathlib4/tree/58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf}{Mathlib v4.37.1}}
\newcommand{\leanarchive}{\href{https://doi.org/10.5281/zenodo.25656756}{\texttt{Erdos\_216\_Source.zip} (Zenodo)}}
\begin{document}
\begin{abstract}
We give a complete, unconditional, Lean-verified proof of Erd\H{o}s Problem 216 for $k\ge7$ that is shorter and significantly simpler than the original proof by Horton. For every $n\ge1$ we construct $n$ points in general position in the plane with no empty convex $k$-gon for any $k\ge7$. Following Valtr and Matou\v{s}ek, we replace binary digit comparisons with a geometric argument. Among any seven marks, three form a triangle containing another point of the set in its interior. Allowing that point to be marked removes the convexity assumption from the four-point lemma and leads to a more parsimonious Lean formalization than the previous attempts.
\end{abstract}
\maketitle\vspace{-19pt}
\raggedbottom\enlargethispage{7pt}
\setlength{\abovedisplayskip}{4pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{4pt plus 1pt minus 2pt}
\begin{mainthm}[Horton \cite{H}]
For every positive integer $n$ there is a set of $n$ points in the plane, no three collinear, with no empty convex $k$-gon for any $k\ge7$.
\end{mainthm}
\noindent
A polygon is \emph{empty} if no point of the set lies inside it. We follow Valtr \cite[Thm.~3.8]{V} and Matou\v{s}ek \cite[\S3.2]{M}.
\begin{proof}
Order by $x$. Starting with $H_1=\{(0,0)\}$, construct $H_n=L\cup U$ with abscissae $0,\ldots,n-1$ by taking
\[
 L=\{(2x,y):(x,y)\in H_{\lceil n/2\rceil}\},\qquad
 U=\{(2x+1,y+M):(x,y)\in H_{\lfloor n/2\rfloor}\}.
\]
The copies alternate. Choose $M$ large enough that $U$ lies above every line through two points of $L$, and $L$ below every line through two points of $U$. Only finitely many lines occur, and all upper lines rise with $M$. Separation and induction exclude collinear triples. The maps $(x,y)\mapsto(2^jx+c,y+d)$ preserve order and the side of each line, so every recursive split has these properties.

\medskip\noindent
\emph{Four marks.} Among any four marks there are two, $a<b$, with a point $a<w<b$ above $ab$. In the smallest copy containing the marks, both parts have marks. If at least two marks are lower, an intervening upper point works. Otherwise two upper marks lie on the same side of the lone lower mark. The nearer one lies above the line from the lower mark to the farther one, since the lower mark lies below the line through both upper marks. Reverse upper and lower for a point below $ab$.
\par\smallskip{\centering
\begin{tikzpicture}[x=1cm,y=.9cm,font=\small,line join=round]
\draw (0,0)--(3.3,.23);
\draw[densely dashed,gray] (1.35,.095)--(1.35,1.35);
\fill (0,0) circle(1.65pt) node[below]{$a$};
\fill (3.3,.23) circle(1.65pt) node[below]{$b$};
\draw[inkblue,thick,fill=white] (1.35,1.35) circle(1.95pt) node[above]{$w$};
\node at (1.65,-.78) {Two lower marks};
\begin{scope}[xshift=5.55cm]
\draw (0,0)--(3.3,1.4);
\draw[densely dashed,gray] (0,1.1)--(3.3,1.4);
\fill (0,0) circle(1.65pt) node[below]{$a$};
\fill (3.3,1.4) circle(1.65pt) node[above]{$b$};
\fill[inkblue] (1.43,1.23) circle(1.9pt) node[above]{$w$};
\node at (1.65,-.78) {One lower mark};
\end{scope}
\begin{scope}[xshift=11.1cm]
\draw[fill=inkblue!5] (0,0)--(3.3,.08)--(2.05,1.55)--cycle;
\draw[densely dashed,gray] (0,0)--(1.35,.47)--(3.3,.08);
\fill (0,0) circle(1.65pt) node[below]{$a$};
\fill (3.3,.08) circle(1.65pt) node[below]{$b$};
\fill (2.05,1.55) circle(1.65pt) node[above]{$t$};
\fill[inkblue] (1.35,.47) circle(1.9pt) node[above right=0pt]{$w$};
\node at (1.65,-.78) {The enclosing triangle};
\end{scope}
\end{tikzpicture}\par}\smallskip
\noindent
\emph{At least seven marks.} In the smallest copy containing them, both parts have marks and one has at least four. Suppose this is $L$. Choose an upper mark $t$. Inside $L$ the four-mark argument gives marks $a<b$ and a point $a<w<b$ above $ab$.
With $[pqr]=\det(q-p,r-p)$, we have $[abw]>0$ and, since $t$ lies above $aw$ and $wb$, also $[awt],[wbt]>0$. Now
\[
 [abt]w=[wbt]a+[awt]b+[abw]t,\qquad [abt]=[wbt]+[awt]+[abw].
\]
Thus $w$ lies strictly inside triangle $abt$. If instead the upper part has at least four marks, use a point below $ab$ and a lower mark $t$ instead. All three signs reverse and the conclusion is unchanged. A marked $w$ cannot be a vertex of the hull. An unmarked $w$ prevents emptiness.
\end{proof}
\noindent{\footnotesize\textbf{Formal verification.} In Lean~4.37.1 with \mathlibversion, the theorem in namespace \texttt{Erdos216} is\par
\smallskip
\noindent\hspace*{1em}\texttt{theorem paper\_theorem (n : $\mathbb N$) :}\par
\noindent\hspace*{2em}\texttt{$\exists$ P : Finset (EuclideanSpace $\mathbb R$ (Fin 2)),}\par
\noindent\hspace*{3em}\texttt{P.card = n $\land$ InGeneralPosition P $\land$ $\forall$ k $\ge$ 7, $\neg$ HasEmptyPolygon k P}\par
\smallskip
\noindent\texttt{HasEmptyPolygon} requires $k$ vertices in convex position with no other point of $P$ in their \texttt{convexHull} over $\mathbb R$. General position excludes points on open edges. Axioms used are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Excluding blanks and comments, we count 416 lines versus 565--933 in \cite{Lean}. Definitions vary. See \leanarchive{}. \par}
\par\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} 
The author directed and reviewed the work and takes full responsibility for it. Tools from Orchestration AI, Anthropic, OpenAI and Orly AI assisted with proofs, literature searches, computation and drafting.\par}

\end{document}